\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=26mm,bottom=25mm,headheight=15pt,headsep=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{123449}
\definecolor{accent}{HTML}{096861}
\usepackage[colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
pdftitle={Exceptional couplings in Neumann harmonic chains},
pdfauthor={Daniel Cahill, research direction. AI-developed proof and manuscript.}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\R}{\mathbb R}
\newcommand{\Om}{\mathcal R}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\id}{\mathrm I}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\half}{\tfrac12}
\newcommand{\qt}{\tfrac14}

\newcommand{\pair}[3]{C_{#1}(#2,#3)}
\begin{document}
\thispagestyle{plain}
\noindent{\small\color{accent}\bfseries MATHEMATICAL PHYSICS \quad / \quad RESEARCH MANUSCRIPT}
\par\vspace{7pt}
\noindent{\fontsize{24}{28}\selectfont\bfseries\color{ink}Exceptional couplings in Neumann\\[3pt]harmonic chains\par}
\vspace{7pt}
\noindent{\large Daniel Cahill}\hfill{\small 28 December 2026}\\[-2pt]
{\small Research direction \enspace$\cdot$\enspace AI-developed proof and manuscript}
\par\vspace{9pt}
\hrule
\vspace{9pt}
\noindent\textbf{Abstract.}
Becker, Menegaki and Yu asked whether the couplings producing a multiple
eigenvalue of their Neumann polynomial are dense outside $[-1/4,1/4]$ as
the chain length varies. We prove density on both open rays. We also
classify the modes of the free spring matrix which vanish at both
reservoirs. The two tests use different cosine grids. Their denominators
are $N$ and $N-1$, respectively, and the second test requires equal
parity. At each sufficiently large grid size a common coupling approximates
any prescribed point on either ray with error $O(N^{-1})$. For rational
couplings we give exact divisibility tests for every length.

\sect{The question and the two matrices}
Index $N\ge3$ sites by $0,\ldots,N-1$. Write $L_r$ for the graph Laplacian
of the edges $\{j,j+r\}$ contained in this interval. In particular,
$(L_r u)_j$ sums $u_j-u_i$ over existing neighbours at distance $r$.
Write $L=L_1$. With unit masses and nearest-neighbour strength one,
the two matrices from \cite[eqs.~(3.3)--(3.4)]{BMY} are
\begin{equation}\label{both}
 T_N=(1+4\omega)L-\omega L^2+\eta\id,\qquad
 S_N=L+\omega L_2+\eta\id .
\end{equation}
Here $\eta\ge0$ is uniform pinning. With $b_j=e_j-e_{j+1}$, multiplication
of the tridiagonal matrix gives
\[
 S_N=T_N-\omega(b_0b_0^{\mathsf T}+b_{N-2}b_{N-2}^{\mathsf T}).
\]
Indeed $4L-L^2$ has the distance-two edges of $L_2$ and one additional
copy of each terminal bond.

\noindent\textbf{Published question.}
The opening paragraph of \cite[\S3.1.2]{BMY} names $T_\omega$, the
polynomial $T_N$ in \eqref{both}, and compares with Proposition 3.1.
Put $\Om=(-\infty,-\qt)\cup(\qt,\infty)$. For fixed $\eta\ge0$, is
\[
 \{\omega\in\Om:\ \exists N\ge3,\ T_N \text{ has a repeated eigenvalue}\}
\]
dense in $\Om$? The answer is yes, even after deleting any finite set
of lengths. The examples following that paragraph concern $S_N$ and
two heat baths. A separate theorem below treats exactly that matrix.
The signed question is algebraic. The spring model in (3.3) assumes
$\omega>0$.

\newpage
\sect{Exact tests at a fixed length}
Put $c_{m,k}=\cos(\pi k/m)$, $0\le k\le m$, and set
\begin{equation}\label{C}
 \pair{m}{k}{l}=-\frac{1}{2(c_{m,k}+c_{m,l})},
 \qquad p(c)=2-2c+4\omega(1-c^2)+\eta .
\end{equation}
Throughout, pairs with zero denominator are omitted. A \emph{dark mode}
is a nonzero eigenvector of $S_N$ which is zero at both endpoints.
Dimensions count spatial modes over $\R$.

\begin{theorem}\label{tests}
For any real $\omega,\eta$ the following tests are exact.
\begin{enumerate}
\item $T_N$ has a multiple eigenvalue precisely when
$\omega=\pair{N}{k}{l}$ for some $0\le k<l<N$.
Each such pair contributes one double eigenvalue.
\item With $M=N-1$, a dark mode exists precisely when
$\omega=\pair{M}{k}{l}$ for some $0\le k<l\le M$ with $k\equiv l\bmod 2$.
Each such pair contributes one independent mode
\begin{equation}\label{vec}
 u_j=\cos(\pi k j/M)-\cos(\pi l j/M),\quad 0\le j\le M ,
\end{equation}
of eigenvalue $p(c_{M,k})$. These modes span all dark eigenspaces.
\end{enumerate}
All listed couplings lie in $\Om$. Neither test depends on $\eta$.
\end{theorem}

\begin{proof}
For part 1 use $v^{(k)}_j=\cos((j+\half)\pi k/N)$, $0\le k<N$.
The values at $-1,N$ equal those at $0,N-1$, respectively. Cosine
addition gives $Lv^{(k)}=(2-2c_{N,k})v^{(k)}$ including both end rows.
The first components are positive, and the $N$ eigenvalues are
distinct, hence these vectors form a basis. Substitution gives
$T_N$ eigenvalues $p(c_{N,k})$. The difference factors as
\begin{equation}\label{fact}
 p(c)-p(d)=-2(c-d)\{1+2\omega(c+d)\}.
\end{equation}
The polynomial has degree at most two and is never constant. This
proves the first assertion, including multiplicity.

For part 2 define the reflected averaging operator $A$ by
\[
 (Au)_0=u_1,\qquad (Au)_M=u_{M-1},\qquad
 (Au)_j=(u_{j-1}+u_{j+1})/2\quad (0<j<M).
\]
Set $D=\diag(2,1,\ldots,1,2)$. The key identities are
\begin{equation}\label{reflection}
 2(\id-A)=D L,\qquad 4(\id-A^2)=D L_2 .
\end{equation}
For the second identity extend $u$ evenly across $0$ and $M$ with
period $2M$. Then $4(\id-A^2)u$ has entries
$2u_j-u_{j-2}-u_{j+2}$. An absent neighbour at $j=1$ or $M-1$
reflects to $j$ and contributes zero. At an endpoint the existing
edge occurs twice. For $M=2$ both missing terms at the middle site
vanish. The first identity follows directly.
\newpage
\noindent\textit{Proof of Theorem~\ref{tests}, continued.}
For a vector with $u_0=u_M=0$ we have $Du=u$. Thus \eqref{reflection}
and invertibility of $D$ give the equivalence
\begin{equation}\label{pA}
 S_Nu=\mu u\quad\Longleftrightarrow\quad
 [2(\id-A)+4\omega(\id-A^2)+\eta\id]u=\mu u .
\end{equation}
The vectors $f^{(k)}_j=\cos(\pi k j/M)$, $0\le k\le M$, are eigenvectors
of $A$ with distinct eigenvalues $c_{M,k}$ by addition and reflection.
They form a basis, although $A$ need not be symmetric in the Euclidean
inner product. The right side of \eqref{pA} is the eigenvalue equation
for $p(A)$, so at most two frequencies occur. At $j=0$ every basis
vector has value one. Two frequencies are therefore necessary and
their coefficients are opposite. At $j=M$ the values are $(-1)^k$,
so parity must agree. Conversely the difference \eqref{vec} for each
listed pair satisfies both endpoint constraints and \eqref{pA} by
\eqref{fact}. It is nonzero at site one. Distinct pairs for fixed
$\omega$ have different eigenvalues, by the degree bound. Finally
$|c_{m,k}+c_{m,l}|<2$ for distinct grid points, giving $|\omega|>1/4$.
\end{proof}

\sect{Density on both rays}
\begin{theorem}\label{main}
Fix $w\in\Om$. For every sufficiently large integer $n$ there is
$w_n\in\Om$ for which $T_n$ has a repeated eigenvalue and $S_{n+1}$
has a dark mode, simultaneously for every $\eta$. One may arrange
$|w_n-w|\le 12\pi |w|^2/n$. Each exceptional set, taken over all
lengths, is countable and dense in $\Om$.
\end{theorem}
\begin{proof}
Choose $\theta\in(0,\pi)$ with $\cos\theta=-1/(4w)$. Put
$k=\lfloor n\theta/\pi\rfloor$, $l=k+2$. Eventually $0\le k<l<n$.
The two angles differ from $\theta$ by at most $\pi/n$ and $2\pi/n$,
respectively. Let $s_n=2(c_{n,k}+c_{n,l})$, $s=-1/w$.
The cosine is $1$-Lipschitz, so $|s_n-s|\le6\pi/n$. For
$n>12\pi |w|$ we have $|s_n|>|s|/2$ and
\[
 |{-1}/{s_n}-w|=\frac{|s_n-s|}{|s_n|\,|s|}
 \le 12\pi |w|^2/n .
\]
Set $w_n=-1/s_n$. Both tests apply because $l-k=2$.
There are finitely many pairs at each length. The asserted density
and countability follow, including on each ray separately.
\end{proof}

\noindent The size shift is essential to this construction. The result
does not assign a resonant length to every $w\in\Om$. Indeed all
exceptional couplings are algebraic, since the cosines are half sums
of roots of unity and their inverses.

\medskip
\noindent\textbf{The shift by one site.}
For instance, take $n=5$ and $(k,l)=(2,4)$. On a common grid of
angles the two frequencies are marked in green below.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(360,70)
\put(1,47){\makebox(45,12)[l]{$T_5$}}
\put(1,18){\makebox(45,12)[l]{$S_6$}}
\color{ink}
\put(54,53){\line(1,0){216}}\put(54,24){\line(1,0){270}}
\multiput(54,53)(54,0){5}{\makebox(0,0){\rule{4pt}{4pt}}}
\multiput(54,24)(54,0){6}{\makebox(0,0){\rule{4pt}{4pt}}}
\color{accent}
\multiput(162,53)(108,0){2}{\makebox(0,0){\rule{9pt}{9pt}}}
\multiput(162,24)(108,0){2}{\makebox(0,0){\rule{9pt}{9pt}}}
\put(162,29){\line(0,1){19}}\put(270,29){\line(0,1){19}}
\color{ink}
\put(39,1){\makebox(30,12){$0$}}\put(93,1){\makebox(30,12){$\pi/5$}}
\put(142,1){\makebox(40,12){$2\pi/5$}}\put(196,1){\makebox(40,12){$3\pi/5$}}
\put(250,1){\makebox(40,12){$4\pi/5$}}\put(309,1){\makebox(30,12){$\pi$}}
\end{picture}
\end{center}
\noindent The two cosines add to $-1/2$ by summing the fifth roots
of unity. Thus $\omega=1$ produces both a double eigenvalue of $T_5$
and a dark mode of $S_6$. Both selected indices are even.

\newpage
\sect{What the end reservoirs can reach}
For \cite[eqs.~(3.1)--(3.2)]{BMY} the column drift on states is
$F=-M_{[N]}^{\mathsf T}$ in momentum--position order. Write
\[
 F=\begin{pmatrix}-\Gamma&-S_N\\ \id&0\end{pmatrix},\qquad
 B=\begin{pmatrix}\sigma_0 e_0&\sigma_M e_M\\0&0\end{pmatrix},\qquad
 Q_t=\int_0^t e^{sF}BB^{\mathsf T}e^{sF^{\mathsf T}}\,ds .
\]
Here $\Gamma$ is diagonal, supported at $0,M$, with positive endpoint
entries, and $\sigma_0,\sigma_M>0$. These are two independent
Langevin reservoirs. Scalar normalization of each noise is immaterial.

\begin{theorem}\label{reach}
If $d_N$ is the number of pairs in Theorem~\ref{tests}(2) at the given
coupling, then $\dim\ker Q_t=2d_N$ for every $t>0$. In particular the
Ornstein--Uhlenbeck hypoellipticity test fails precisely at these
couplings.
\end{theorem}
\begin{proof}
For any $y$ the quadratic form $y^{\mathsf T}Q_ty$ integrates
$\|B^{\mathsf T}e^{sF^{\mathsf T}}y\|^2$. Vanishing is equivalent by
continuity and the exponential series to orthogonality to every column
of $F^jB$, $j\ge0$. Let $W$ be the span of $S_N^je_i$ for
$i=0,M$ and $j\ge0$. Then $W\oplus W$ is $F$-invariant and contains
the columns of $B$. Conversely, in the column span generated by
$F^jB$, any $(v,0)$ gives $(0,v)$ since
$F(v,0)=(-\Gamma v,v)$ and $\Gamma v$ is supported at the endpoints.
Acting again gives $(-S_Nv,0)$. This proves equality with $W\oplus W$.

Symmetry makes $W^\perp$ invariant under $S_N$. It has an orthogonal
eigenbasis, necessarily vanishing at the endpoints. Every such
eigenvector is orthogonal to $W$ by moving $S_N^j$ across the inner
product. Hence $\dim W^\perp=d_N$. The final assertion uses the
standard covariance criterion as in \cite[\S2.1]{BMY}.
\end{proof}

\noindent\textbf{A transpose matters at zero frequency.}
Equation (3.9) in \cite{BMY} places $-M_{[N]}=F^{\mathsf T}$ on the
left of the noise covariance. With that order the generated space is
$W\oplus S_NW$. Indeed $(v,0)$ now gives $(0,-S_Nv)$ and then
$(-S_Nv,0)$, and this space is invariant. The nullity is therefore
$2d_N+\dim(W\cap\ker S_N)$. The two ranks agree for invertible $S_N$.
At zero pinning and positive coupling the latter convention adds one
null direction, since the constant vector spans $\ker S_N$ and is
orthogonal to all dark modes.

\medskip
\noindent\textbf{Physical scope.}
For $\omega>0,\eta>0$ the potential is positive definite. The
projection onto a dark unit eigenvector with eigenvalue $\mu$ obeys
$\dot q=p$, $\dot p=-\mu q$ without friction or noise, preserving
$(p^2+\mu q^2)/2$. For $\eta=0$ a free translation is present,
so covariance rank at finite time alone gives no confinement.
For $\omega<0$ the algebraic analysis still holds, but stability
requires a separate check. For example $\eta>4|\omega|$ suffices
since $\langle u,L_2u\rangle\le4\|u\|^2$ by the edge inequality
$(a-b)^2\le2(a^2+b^2)$.

\newpage
\sect{Rational couplings and finite lengths}
Let $[r\mid m]$ denote the indicator of divisibility. Write $a_N$
for the number of double eigenvalues of $T_N$ and $M=N-1$.

\begin{corollary}\label{arith}
For rational $\omega$, both $a_N$ and $d_N$ vanish unless
$|\omega|\in\{1/3,1/2,1\}$. Their exact values are as follows.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}cll@{}}
\toprule
$\omega$ & $a_N$ & $d_N$\\
\midrule
$1/3$ & $0$ & $[6\mid M]$\\
$-1/3$ & $[3\mid N]$ & $[6\mid M]$\\
$1/2$ & $0$ & $[4\mid M]$\\
$-1/2$ & $[2\mid N]$ & $[4\mid M]$\\
$1$ & $[5\mid N]+[6\mid N]$ & $[3\mid M]+[5\mid M]+[12\mid M]$\\
$-1$ & $[3\mid N]+[5\mid N]+[6\mid N]$ & $[3\mid M]+[5\mid M]+[12\mid M]$\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}
\begin{proof}
For any collision, $-1/\omega=2c+2d$ is an algebraic integer.
If rational it is an integer, nonzero and of absolute value below
four. We first list pairs for positive $\omega$, so $c+d<0$.
Use the elementary cyclotomic facts proved below. If $c+d\le-1$,
neither summand has a positive conjugate, since the other is always
at least $-1$. A cosine arising from a root of order $r>4$ has the
positive conjugate $\cos(2\pi/r)$. This leaves $-1,-1/2,0$, with
distinct pairs $\{-1,-1/2\}$ or $\{-1,0\}$ for the two sums.

For $c+d=-1/2$, using $-1$ or $-1/2$ gives $\{-1,1/2\}$ or
$\{-1/2,0\}$. Otherwise the mean of each summand over conjugations
is at least $-1/4$, with equality only at order five. Indeed this
mean is $\mu_{\rm M}(r)/\varphi(r)$, with $\mu_{\rm M}$ the
M\"obius function. The orders with $\varphi(r)\le4$ are
$1,2,3,4,5,6,8,10,12$, directly from the prime-power formula.
Thus both remaining orders must be five, giving
$\{\cos(2\pi/5),\cos(4\pi/5)\}$, whose sum is $-1/2$.

In units of $\pi$ the first two pairs are $(1,2/3)$ and $(1,1/2)$.
For $\omega=1$ the three pairs are $(1,1/3)$, $(2/3,1/2)$ and
$(2/5,4/5)$. Replace each angle fraction $x$
by $1-x$ for negative $\omega$. For $T_N$ multiply by $N$ and
require integral indices strictly below $N$. For $S_N$ multiply by
$M$ and require integers with even difference. The five differences
in absolute value are $1/3,1/2,2/3,1/6,2/5$. These tests give the
table.
\end{proof}

\newpage
\sect{Arithmetic details and verification}
\noindent\textbf{Cyclotomic facts used in Corollary~\ref{arith}.}
Take a common primitive root $\zeta$ of order $h$ divisible by the
orders of all roots in a pair. The maps $\zeta\mapsto\zeta^a$ for
$a$ a unit modulo $h$ act by automorphisms. To recall the argument,
let $f$ be the monic minimal polynomial of $\zeta$. It divides
$X^h-1$ over the integers. For a prime $p\nmid h$, if $\zeta^p$
had a different minimal polynomial $g$, then $f(X)$ would divide
$g(X^p)$. Reduction modulo $p$ would make $\bar f$ divide $\bar g^p$,
contradicting squarefreeness of $X^h-1$ modulo $p$ since $fg$
divides it over the integers. Iteration over prime factors gives
the assertion, and each image generates the same field.

For $r\mid h$, reduction onto the units modulo $r$ is surjective by
the Chinese remainder theorem, with equal fibre sizes. Thus a primitive
root of order $r$ ranges uniformly over all primitive roots of that
order. Their sum is $\mu_{\rm M}(r)$ by M\"obius inversion of the sum
of all $r$th roots, which is zero for $r>1$ and one for $r=1$.
Taking real parts gives the mean used above. Conjugations preserve
each rational sum even when the two orders share factors.

\medskip
\noindent\textbf{Two checks at five sites.}
At $\omega=1/2$ the spatial vector $(0,1,-2,1,0)$ has eigenvalue
$4+\eta$, recovering \cite[\S3.1.2]{BMY}, while $T_5$ has simple
spectrum. At $\omega=1$ the indices $2,4$ give a double eigenvalue
of $T_5$, while $d_5=0$. Thus neither condition implies the other at
fixed length. The accompanying exact check computes a characteristic
polynomial gcd for $T_N$ and a phase-space reachability rank for $S_N$.

\medskip
\noindent\textbf{Scope and attribution.}
The pinned Lean 4 proof verifies the published density statement
and simultaneous existence of an endpoint-vanishing eigenvector.
The converse, explicit error constant, covariance and arithmetic
arguments are mathematical proofs in this paper. The harmonic model
omits anharmonic scattering and the atomic interface structure relevant
to phonon measurements in semiconductors such as AlN and SiC \cite{Liu}.
No value of thermal conductivity or device temperature follows.
Daniel Cahill directed the research. AI developed the proofs, wrote
the manuscript and implemented the verification. This draft has not
undergone independent human peer review.


\begin{thebibliography}{9}\small\raggedright
\bibitem{BMY}
S. Becker, A. Menegaki and J. Yu.
Spectral analysis and phase transitions for long-range interactions
in harmonic chains of oscillators.
\emph{J. Math. Pures Appl.} \textbf{204} (2025), 103796.
\doi{10.1016/j.matpur.2025.103796}.
Preprint \href{https://arxiv.org/abs/2309.00945}{arXiv:2309.00945}.
\bibitem{Liu}
F. Liu et al. Probing phonon transport dynamics across an interface
by electron microscopy. \emph{Nature} \textbf{642} (2025), 941--946.
\doi{10.1038/s41586-025-09108-6}.
\end{thebibliography}
\end{document}